\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[hidelinks,pdfauthor={Lin Tao},pdftitle={Minimum scalar observation locks for entropy stability in calibrated quantum states}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\diag}{\operatorname{diag}}
\title{Minimum scalar observation locks for entropy stability in calibrated quantum states}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\small\texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}\maketitle
\begin{abstract}
Recovering a quantum state's entropy from noisy finite observations need not require recovering its entire density matrix. For a known rank-$r$ uniform target and a calibrated leakage probability, we prove a sharp criterion in terms of the kernel of a linear map on the zero-leakage tangent space. Its projection onto traceless support perturbations determines whether the entropy loss scales linearly or quadratically with measurement error, whereas its full dimension determines state-recovery stability. We derive the exact minimum number of additional scalar observations attaining each improved rate and construct physical binary effects attaining both counts. An actual normalized positive rank-$r$ lift establishes all lower bounds. A retained-outcome support-filter measurement realizes quadratic entropy stability even in the presence of square-root state uncertainty; simply appending a leakage measurement may fail.
\end{abstract}

\section{Finite calibrated observations}
Let $P$ be an independently known orthogonal projection of rank $r\ge2$ in a fixed finite-dimensional real or complex Hilbert space, and $Q=I-P$. Our noiseless target is $\rho_*=P/r$. Let $E_i$ be a fixed finite menu of Hermitian effects $0\le E_i\le I$ (all outcomes retained), and put $L(X)=(\Tr E_i X)_i$, a real linear map. We additionally measure the genuine leakage probability $\Tr Q\rho$. A compatible state is an arbitrary density matrix $\rho$ with
\[
\|L(\rho-\rho_*)\|_\infty\le\delta,\qquad \Tr Q\rho\le\delta .
\]
Every measured probability has deterministic absolute tolerance $\delta$. There is no assumption of a low-rank unknown state, no postselection and no additional information concerning its cross block. We ask how accurately the record determines the state and the minimum compatible entropy:
\[
 R(\delta)=\sup_{\rho}\tfrac12\|\rho-\rho_*\|_1,\qquad
 D(\delta)=\log r-\inf_{\rho} S(\rho),
\]
where $S$ is von Neumann entropy in nats, and the extrema are over the compatible set. The geometry of exact matrix recovery has long been studied in low-rank tomography \cite{baldwin,sturm,sremac}. Our question is instead a fixed calibrated target, and the number of scalar augmentation measurements needed to preserve a particular nonlinear resource, as compared with recovering the complete matrix.

Write $\mathcal S$ for the real vector space of traceless Hermitians on $PH$ ($T=T^*$) and $\mathcal C$ for cross blocks $C:QH\to PH$. Define the real linear map
\[
 M(T,C)=L\!\begin{pmatrix}T&C\\ C^*&0\end{pmatrix},
 \quad K=\ker M,\quad K_P=\pi_{\mathcal S} K .
\]
The zero-$Q$ tangent space is not itself the set of differences of physically admissible states. A kernel argument alone is therefore not a sufficient lower bound.

\section{Sharp classification}
\begin{theorem}\label{thm:main}
If $M(T,0)=0$ for a nonzero $T\in\mathcal S$, then both $R(0)$ and $D(0)$ are positive (a genuine exact alias). Otherwise the exact fiber is a singleton and the following rates are sharp as $\delta\downarrow0$:
\begin{center}
\begin{tabular}{lll}\toprule
Tangent kernel & State radius $R$ & Entropy loss $D$\\\midrule
$K=0$ & $\Theta(\delta)$ & $\Theta(\delta^2)$\\
$K\ne0,\ K_P=0$ & $\Theta(\sqrt\delta)$ & $\Theta(\delta^2)$\\
$K_P\ne0$ & $\Theta(\sqrt\delta)$ & $\Theta(\delta)$\\\bottomrule
\end{tabular}
\end{center}
All upper bounds are for arbitrary mixed states, all lower bounds are attained by rank-$r$ states, and all dimensions, effects and $P$ are fixed. The last row assumes singleton exact support restriction as above.
\end{theorem}
\begin{proof}
Write $\rho=\begin{pmatrix}A&B\\ B^*&D_Q\end{pmatrix}$ and $t=\Tr D_Q$. Positivity implies $|u^*Bv|^2\le(u^*Au)(v^*D_Qv)$, so $\|D_Q\|_{\op}\le t\le\delta$ and $\|B\|_{\op}^2\le\delta$. In exact data $D_Q=B=0$, so uniqueness is equivalent to injectivity of $T\mapsto M(T,0)$. A nonzero supported traceless kernel direction gives positive rank-$r$ states $P/r+sT$ for small fixed $s\ne0$, all exact and with strictly smaller entropy. This proves the first assertion.

Suppose now the exact support restriction is injective. Set $T=A-(1-t)P/r$. Then
\[
 \rho-\rho_*=\begin{pmatrix}T&B\\B^*&0\end{pmatrix}
 +\begin{pmatrix}-tP/r&0\\0&D_Q\end{pmatrix}.
\]
The second term has trace norm $2t$, whence $\|M(T,B)\|_\infty\le3\delta$. The bounded inverse of $M$ on $\mathcal S\oplus\{0\}$ gives $\|T\|_{\op}=O(\sqrt\delta)$ by the cross bound. Thus $R=O(\sqrt\delta)$. If $K=0$, bounded invertibility of the finite-dimensional map on its range improves both $T$ and $B$ to $O(\delta)$. If $K_P=0$, the map $J:M(T,C)\mapsto T$ is well-defined on $\operatorname{ran}M$, hence bounded; this improves $T$ alone to $O(\delta)$.

For the entropy bound, if $\lambda_{\max}(\sigma)\le q=1/r+\eta$ with $\eta$ small, the distribution with $r-1$ entries $q$, one entry $1-(r-1)q$, and all others zero majorizes every spectrum with that cap: its partial sums are $\min(jq,1)$. Hence by Schur concavity and a Taylor expansion about the uniform positive spectrum,
\[
 S(\sigma)\ge -(r-1)q\log q-[1-(r-1)q]\log[1-(r-1)q]
             \ge\log r-C_r\eta^2.
\]
The $O(\sqrt\delta)$ state radius gives $D=O(\delta)$. But when $K_P=0$, for any unit $(u,v)$,
\begin{align*}
\langle \rho(u,v),(u,v)\rangle
&\le(1/r+C\delta)\|u\|^2+2\|B\|_{\op}\|u\|\|v\|+\delta\|v\|^2\\
&\le(1/r+C\delta+2r\|B\|_{\op}^2)\|u\|^2+(\delta+1/(2r))\|v\|^2\\
&\le 1/r+C'\delta .
\end{align*}
Young's inequality and the fixed target spectral gap control the effect of the cross block, although its size can still be $O(\sqrt\delta)$. It follows that $D=O(\delta^2)$. Unlike a generic two-sided entropy continuity bound \cite{audenaert}, we bound only the loss relative to a flat nonzero spectrum.

To prove all lower bounds, take any fixed $(T,C)\in K$, set $A_s=P/r+sT$ and $B_s=sC$, and form
\[
 H_s=\begin{pmatrix}A_s&B_s\\B_s^*&B_s^*A_s^{-1}B_s\end{pmatrix},\quad
 Z_s=1+\Tr(B_s^*A_s^{-1}B_s),\quad \rho_s=H_s/Z_s .
\]
For small $s$, $A_s$ is strictly positive on $PH$. The Gram factor $V_s=\begin{pmatrix}A_s^{1/2}\\B_s^*A_s^{-1/2}\end{pmatrix}$ gives $H_s=V_sV_s^*$, so the lift is rank $r$, positive and exactly trace-normalized. In any fixed matrix norm,
\[
 \rho_s=\rho_*+s\begin{pmatrix}T&C\\C^*&0\end{pmatrix}+O(s^2).
\]
Because $(T,C)$ is in $K$, every actual original row residual and the leakage are $O(s^2)$. Thus $s=c\sqrt\delta$ with fixed sufficiently small $c>0$ makes the state compatible. Any nonzero direction produces trace distance $\Omega(s)$.

Its $r$ nonzero eigenvalues are those of the actual matrix
\[
 W_s=V_s^*V_s/Z_s=\big(A_s+A_s^{-1/2}B_sB_s^*A_s^{-1/2}\big)/Z_s
     =P/r+sT+O(s^2)
\]
on $PH$. Since $\Tr W_s=1$, if $\epsilon_i$ denote deviations from $1/r$, then $\sum_i\epsilon_i=0$ and $\sum_i\epsilon_i^2=s^2\|T\|_F^2+O(s^3)$. Taylor expansion on the positive $r$-dimensional spectrum therefore gives
\[
 \log r-S(\rho_s)=\frac r2 s^2\|T\|_F^2+O(s^3).
\]
Choosing a kernel direction with $T\ne0$ yields $\Omega(\delta)$ entropy loss. For the other cases take any fixed nonzero traceless supported $T_0$ and the actual state $P/r+c\delta T_0$; small fixed $c$ ensures raw compatibility and yields $\Omega(\delta)$ trace distance and $\Omega(\delta^2)$ entropy loss. This proves the table, including real or complex models with their respective tangent spaces.
\end{proof}

\section{Minimum additional scalar observations}
\begin{theorem}\label{thm:count}
For the same fixed original menu and leakage measurement, whether or not its exact support restriction is injective, the least number of additional scalar linear probability readings that achieves $D(\delta)=\Theta(\delta^2)$ equals $\dim K_P$. The least number for $R(\delta)=\Theta(\delta)$ is $\dim K$. Both minima are attained by actual binary effects and complements between $I/4$ and $3I/4$. Equivalently, for $M_{\mathcal C}(C)=M(0,C)$,
\[
 \dim K_P=\dim\mathcal S-(\operatorname{rank}M-\operatorname{rank}M_{\mathcal C}).
\]
\end{theorem}
\begin{proof}
Any $m$ fixed additional scalar readings restrict to a linear map $N$ on $\mathcal S\oplus\mathcal C$. The new tangent kernel $K'=K\cap\ker N$ has dimension at least $\dim K-m$. By Theorem~\ref{thm:main}, quadratic entropy requires $K'\subseteq K\cap(0\oplus\mathcal C)$, otherwise either an exact supported alias or a linear-loss lift remains. Hence $m\ge\dim K-\dim(K\cap(0\oplus\mathcal C))=\dim K_P$. Choose a real Frobenius-orthonormal basis $F_j$ of $K_P\subset\mathcal S$ and append
\[
 E_j=\tfrac12\big(I+F_j/[2\max(1,\|F_j\|_{\op})]\big)
\]
with its complementary effect. These centered measurements see only $T$. A vector in $K$ annihilated by all of them has $T\in K_P$ orthogonal to $K_P$, so $T=0$. This reaches the lower bound by the actual theorem, including exact support injectivity. To get linear trace accuracy, $K'$ must be zero, whence $m\ge\dim K$. Choose instead an orthonormal basis of $K$ identified with its zero-$Q$ Hermitian block matrices, and apply the same binary scaling to each basis element. This kills all kernel directions and realizes the bound. Rank-nullity on $\mathcal S\oplus\mathcal C$ and on $\mathcal C$ gives the displayed formula.
\end{proof}
These are additional fixed scalar readings beyond the already calibrated leakage probability, not counts of independent repetitions or an optimum over predesigned experiments. A complete $m$-outcome POVM supplies at most $m-1$ independent scalar readings. For complex states $\dim\mathcal S=r^2-1$, $\dim\mathcal C=2r(\dim H-r)$ (for real states these are $r(r+1)/2-1$ and $r(\dim H-r)$). The difference in the exact minimum counts is $\dim(K\cap(0\oplus\mathcal C))$; hidden cross-only directions can contribute a large state-recovery cost without a corresponding entropy cost.

\section{A true support filter and an unfiltered counterexample}
\begin{corollary}
If the original menu is a POVM $\{E_i\}$ injective on $\mathcal S$, replacing it by $\{PE_iP\}_i\cup\{Q\}$ gives quadratic entropy stability. The trace radius is still of order $\sqrt\delta$ when $r<\dim H$ and only the filtered joint data are kept.
\end{corollary}
\begin{proof}
The proposed effects sum to $P+Q=I$ and are all positive. Physically use the calibrated projective instrument $P,Q$, then the original measurement on the $P$ outcome, retaining *joint frequencies* $(P,i)$ and every $Q$ failure. The new centered tangent map sees $T$ but no cross block, so its kernel is $0\oplus\mathcal C$. Apply Theorem~\ref{thm:main}. If unfiltered original rows are also retained the combined kernel is a subspace of this one, and the entropy conclusion remains.
\end{proof}
The filter uses the genuine ability to apply the known support projection and changes the effective observation map. It is not equivalent to merely appending a leakage measurement.

For an explicit three-dimensional counterexample set $P=D_0+D_1$, $Q=D_2$, $D_i=|i\rangle\langle i|$, $X_{ij}=(|i\rangle\langle j|+|j\rangle\langle i|)/2$ and use centered observables $D_2$, $(D_0-D_1-2X_{02})/2$, $X_{01}$, and $Y_{01}=(|1\rangle\langle0|-|0\rangle\langle1|)/(2\mathrm i)$ if the state space is complex. Each has norm at most one, so the physical binary effects $(I+O/2)/2$ are strictly interior and all target probabilities are $1/2$. The first row and PSD eliminate the auxiliary exactly, and the remaining rows give the unique $P/2$. Even if $Q$ is directly measured, $T=\diag(1,-1)$, $C=(1,0)^T$ belong to $K$: the imbalance is $2-2=0$. The normalized lift has $A_s=\diag(1/2+s,1/2-s)$, $B_s=s(1,0)^T$, $D_Q=s^2/(1/2+s)$ before normalizing by $1+D_Q$. All anchor and imbalance observations remain exact, actual leakage is of order $s^2$, and the entropy loss is $2s^2+O(s^3)$. This exhibits the linear loss phase with no exact alias. Adding just a supported imbalance measurement removes the one-dimensional $K_P$, restoring quadratic entropy stability while still leaving some cross directions hidden.

\section{Scope and relation to prior work}
Strictly complete quantum tomography separates low-rank states from arbitrary PSD competitors and supplies robust reconstruction under its own global hypotheses \cite{baldwin}. Our fixed specified target with known calibrated leakage is not a global low-rank tomography guarantee. The general PSD error-bound literature also explains square-root behavior near exposed faces \cite{sturm,sremac}. The result here is the sharp target-specific distinction and the exact minimum *physical scalar augmentation* count, proved by a true positive trace-normalized lift and a projection of the tangent kernel. It does not claim novelty for generic rank-nullity or Schur complements. The result remains limited to fixed finite dimensions, known support and deterministic calibrated linear observations, no unknown filter, no two-sided entropy gain or shot-complexity claim. The actual support-sensitive entropy criterion can require strictly fewer observations than linear full-state recovery.

\paragraph{Use of AI.} This work was developed under the author's direction with extensive assistance from OpenAI ChatGPT in mathematical research and manuscript preparation.
\enlargethispage{2\baselineskip}
\end{document}